\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}

\newcommand{\eps}{\varepsilon}
\newcommand{\cut}{\mathrm{cut}}

\title{Maximum Cuts Are Approximate Strong Equilibria\\ in Weighted Max-$k$-Cut Games}
\hypersetup{pdftitle={Maximum Cuts Are Approximate Strong Equilibria in Weighted Max-k-Cut Games},pdfauthor={Sebastian Senge}}
\author{Sebastian Senge\\ Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
In a Max-$k$-Cut game on an edge-weighted graph every vertex is a player who chooses one of $k$ colours and receives the total weight of its incident edges whose other end has a different colour. A colouring is an $\eps$-approximate strong equilibrium if no coalition can recolour so that every member receives strictly more than $1+\eps$ times its old payoff. Let $\eps^*(k)$ be the smallest $\eps$ such that every $k$-colour game has an $\eps$-approximate strong equilibrium. The previous best upper bound is $\eps^*(k)\le 1/(k-1)$, which holds for every Nash equilibrium. We prove that every maximum cut is a $1/(2k)$-approximate strong equilibrium, for every $k\ge 2$, so that $\eps^*(k)\le 1/(2k)$ and $\eps^*(3)\le 1/6$. The proof compares a maximum cut with the deviation and with an average over random recolourings of the movers, and ends in a single linear inequality between eight edge classes. For $k=3$ the constant $1/6$ is attained by a maximum cut of a $9$-vertex instance, so it cannot be improved for arbitrary maximum cuts. We also give an $8$-vertex instance with integer weights, and a $7$-vertex one, for which exhaustive enumeration with exact integer arithmetic shows that no colouring is an $\eps$-approximate strong equilibrium for $\eps<31943/428795\approx 0.07449$, in place of the previous best $1511/21770\approx 0.0694$. Hence $0.07449\le\eps^*(3)\le 1/6$. The exact value of $\eps^*(3)$ is not determined.
\end{abstract}

\section{Introduction}

In the Max-$k$-Cut game, introduced in~[1], the players are the vertices of a graph with non-negative edge weights. Every player picks one of $k$ colours and receives the weight of its edges to vertices of other colours. A strong equilibrium is a colouring from which no coalition can deviate so that every member strictly gains. Whether every weighted Max-$k$-Cut game has one was asked in~[1]; for $k\ge 3$ it was answered in the negative in~[2], where $\eps$-approximate strong equilibria are studied as the natural relaxation: members must gain more than the factor $1+\eps$. Writing $\eps^*(k)$ for the smallest $\eps$ for which every $k$-colour game has an $\eps$-approximate strong equilibrium, the bound $\eps^*(k)\le 1/(k-1)$ is stated in~[2] as a consequence of a result of~[1] on Nash equilibria; it reads $1/2$ for $k=3$. As of version~1 of~[2] this is the best known upper bound, and whether it can be improved is left open there. The best lower bound known to us for $k=3$ is $\eps^*(3)\ge 1511/21770\approx 0.0694$, from a $6$-vertex instance in~[2].

\paragraph{Results.}
\begin{itemize}
\item Theorem~\ref{thm:main}: for every $k\ge2$ every maximum cut is a $1/(2k)$-approximate strong equilibrium. Hence $\eps^*(k)\le 1/(2k)$, and $\eps^*(3)\le 1/6$. The previous best bound is $1/(k-1)$, so the improvement is by a factor $(k-1)/(2k)$, which tends to $1/2$.
\item Proposition~\ref{prop:sharp}: for $k=3$ a $9$-vertex instance has a maximum cut that is not an $\eps$-approximate strong equilibrium for any $\eps<1/6$. So the constant $1/(2k)$ cannot be improved for arbitrary maximum cuts at $k=3$.
\item Proposition~\ref{prop:lower}: an $8$-vertex instance with integer weights has no $\eps$-approximate strong equilibrium for $\eps<31943/428795$, which gives $\eps^*(3)\ge 0.07449$.
\end{itemize}
Together, $0.07449\le \eps^*(3)\le 1/6$.

\begin{table}[h]
\centering
\begin{tabular}{lll}
\toprule
Quantity & Previous best bound & This paper\\
\midrule
$\eps^*(k)$, upper bound & $1/(k-1)$ [1,2] & $1/(2k)$\\
$\eps^*(3)$, upper bound & $1/2$ [1,2] & $1/6$\\
$\eps^*(3)$, lower bound & $1511/21770\approx 0.0694$ [2] & $31943/428795\approx 0.07449$\\
\bottomrule
\end{tabular}
\caption{Bounds on the threshold $\eps^*(k)$.}
\end{table}

\section{Setting}

Let $V$ be a finite set and $w(x,y)=w(y,x)\ge0$ the weight of the edge $xy$. A colouring is a map $s:V\to\{0,\dots,k-1\}$. The payoff of $v$ is
\[
u_v(s)=\sum_{x:\,s(x)\ne s(v)} w(v,x),
\]
and the cut weight is $\cut(s)=\tfrac12\sum_v u_v(s)$. A colouring of maximum cut weight is a \emph{maximum cut}. For $\eps\ge0$, a colouring $s$ is an \emph{$\eps$-approximate strong equilibrium} if there is no non-empty set $C\subseteq V$ and colouring $s'$ that agrees with $s$ outside $C$ such that
\[
u_v(s')>(1+\eps)\,u_v(s)\qquad\text{for every }v\in C.
\]
This is the definition of~[2]; a member with payoff $0$ under $s$ qualifies as soon as its new payoff is positive. For $\eps=0$ these are the strong equilibria of~[1]. Every instance has an $\eps$-approximate strong equilibrium for $\eps$ large enough, because of the finitely many colourings, and $\eps^*(k)$ is the supremum, over all instances with $k$ colours, of the smallest such threshold of the instance. A maximum cut is a Nash equilibrium.

\section{Maximum cuts}

\begin{theorem}\label{thm:main}
Let $k\ge2$ and let $s$ be a maximum cut of a weighted graph. Then $s$ is a $1/(2k)$-approximate strong equilibrium. Consequently $\eps^*(k)\le 1/(2k)$, in particular $\eps^*(3)\le1/6$.
\end{theorem}

\begin{proof}
Let $C$ be a coalition and $s'$ a colouring that agrees with $s$ outside $C$, and suppose $u_v(s')>(1+\frac1{2k})u_v(s)$ for all $v\in C$. A member with $s'(v)=s(v)$ can be removed from $C$ without changing $s'$, and $C$ stays non-empty, since if nobody changes colour then no payoff changes. So $C$ is exactly the set of \emph{movers}, the vertices with $s'(v)\ne s(v)$. Put
\[
U=\sum_{v\in C}u_v(s),\qquad G=\sum_{v\in C}\bigl(u_v(s')-u_v(s)\bigr).
\]
Summing the assumption over $C$ gives $G>U/(2k)$ (also when $U=0$). We show $2kG\le U$, which is a contradiction.

\medskip\noindent\emph{Types and edge classes.} A vertex has \emph{type} $ij$ if $s(v)=i$ and $s'(v)=j$. Movers have $i\ne j$, and the other vertices have type $ii$. In what follows $i,j,l,m$ denote pairwise different colours. Every edge falls into one of the classes of Table~\ref{tab:classes}, or joins two non-movers, or two movers of the same type. The weight of a class is denoted by the same letter, for example $a_0$ is the total weight of the edges of class $a_0$.

\begin{table}[h]
\centering
\begin{tabular}{lccc}
\toprule
class & types of the two ends & under $s$ & under $s'$\\
\midrule
$a_0$ & $ii$, $ij$ & uncut & cut\\
$a_1$ & $jj$, $ij$ & cut & uncut\\
$a_3$ & $ll$, $ij$ & cut & cut\\
$b_4$ & $ij$, $il$ & uncut & cut\\
$b_5$ & $ij$, $ji$ & cut & cut\\
$b_6$ & $ij$, $jl$ & cut & cut\\
$b_7$ & $ij$, $lj$ & cut & uncut\\
$b_8$ & $ij$, $lm$ & cut & cut\\
\bottomrule
\end{tabular}
\caption{Edge classes by the types of their ends. The classes are closed under exchanging the two ends; for instance an edge between types $ij$ and $li$ belongs to $b_6$, with the roles of the two ends exchanged and the colours renamed.}
\label{tab:classes}
\end{table}

To see that the table is complete, note that a pair of a mover of type $ij$ and a non-mover of type $ll$ is of class $a_0$, $a_1$ or $a_3$ according to $l=i$, $l=j$ or neither. For two movers of types $ij$ and $xy$ of different type, the coincidences among $i,j,x,y$ are as follows. None gives $b_8$; $i=x$ alone gives $b_4$; $j=y$ alone gives $b_7$; $i=y$ alone or $j=x$ alone gives $b_6$; and $i=y$ with $j=x$ gives $b_5$. The coincidences $i=x$ and $j=y$ together mean equal types, and $i=x$ with $i=y$ is excluded since $x\ne y$.

All colourings used below give vertices of the same type the same colour and never recolour non-movers, so edges between two non-movers and edges between two movers of the same type never change their status. They are uncut under $s$ in the second case, so they add $0$ to $U$, and they add $0$ to $G$. An edge between two movers is counted twice in $U$ and in $G$, an edge between a mover and a non-mover once. Reading the table,
\begin{equation}\label{eq:UG}
U=a_1+a_3+2(b_5+b_6+b_7+b_8),\qquad G=a_0-a_1+2b_4-2b_7.
\end{equation}

\medskip\noindent\emph{First comparison, with $s'$.} Since $s$ is a maximum cut, $\cut(s')\le\cut(s)$. Only the classes $a_0,a_1,b_4,b_7$ change status, so
\begin{equation}\label{eq:D}
D:=a_0-a_1+b_4-b_7\le 0.
\end{equation}

\medskip\noindent\emph{Second comparison, with random recolourings.} Fix a colour $c$. Let $\tau$ be a uniformly random injective map from the $k-1$ colours other than $c$ into all $k$ colours; then $\tau(j)$ is uniform on the $k$ colours for every $j\ne c$. Define a random colouring $t_c$ from $s$ as follows. A mover of type $ic$ (it enters $c$) gets colour $c$. A mover of type $cj$ (it leaves $c$) gets colour $\tau(j)$. Every other vertex keeps its colour. Vertices of the same type receive the same colour. Since $s$ is a maximum cut, $\mathbb E[\cut(t_c)]\le\cut(s)$ for every $c$. Let
\[
\Phi=\sum_{c}\mathbb E\bigl[\cut(t_c)-\cut(s)\bigr]\le 0 .
\]
Only the colours $c$ that occur in the type of a moving end matter for an edge. We compute the coefficient of each class in $\Phi$, as the sum over $c$ of the expected change of the status of an edge of that class (cut $=1$).
\begin{itemize}
\item $a_0$ (ends $ii$ and $ij$, uncut). For $c=j$ the mover goes to $j$ and the edge becomes cut: $+1$. For $c=i$ the mover goes to $\tau(j)$ and the edge is cut unless $\tau(j)=i$: $+(1-1/k)$. Other $c$ move no end. Coefficient $2-1/k$.
\item $a_1$ (ends $jj$ and $ij$, cut). For $c=j$ the mover goes to $j$ and the edge becomes uncut: $-1$. For $c=i$ the mover goes to $\tau(j)$ and the edge stays cut unless $\tau(j)=j$: $-1/k$. Coefficient $-(1+1/k)$.
\item $a_3$ (ends $ll$ and $ij$, cut). For $c=j$ the mover goes to $j\ne l$: $0$. For $c=i$ it goes to $\tau(j)$, and the edge is uncut if $\tau(j)=l$: $-1/k$. Coefficient $-1/k$.
\item $b_4$ (ends $ij$ and $il$, uncut). For $c=j$ the first end goes to $j$ and the second stays at $i$: $+1$. For $c=l$ likewise $+1$. For $c=i$ both leave, to $\tau(j)\ne\tau(l)$: $+1$. Coefficient $3$.
\item $b_5$ (ends $ij$ and $ji$, cut). For $c=j$ the first goes to $j$ and the second to $\tau(i)$: the edge is uncut if $\tau(i)=j$, $-1/k$. For $c=i$ likewise $-1/k$. Coefficient $-2/k$.
\item $b_6$ (ends $ij$ and $jl$, cut). For $c=j$ the first goes to $j$ and the second to $\tau(l)$: $-1/k$. For $c=i$ the first goes to $\tau(j)$ and the second stays at $j$: $-1/k$. For $c=l$ the first stays at $i$ and the second goes to $l$: $0$. Coefficient $-2/k$.
\item $b_7$ (ends $ij$ and $lj$, cut). For $c=j$ both go to $j$ and the edge becomes uncut: $-1$. For $c=i$ the first goes to $\tau(j)$ and the second stays at $l$: $-1/k$. For $c=l$ likewise $-1/k$. Coefficient $-(1+2/k)$.
\item $b_8$ (ends $ij$ and $lm$, cut). For $c=j$ and $c=m$ one end moves to a colour that is different from the colour of the other end: $0$. For $c=i$ the first goes to $\tau(j)$ and the edge becomes uncut if $\tau(j)=l$: $-1/k$. For $c=l$ likewise $-1/k$ (the second end goes to $\tau(m)$, uncut if $\tau(m)=i$). Coefficient $-2/k$.
\end{itemize}
Multiplying $\Phi\le 0$ by $k$ gives
\begin{equation}\label{eq:E}
k\Phi=(2k-1)a_0-(k+1)a_1-a_3+3k\,b_4-2b_5-2b_6-(k+2)b_7-2b_8\le 0.
\end{equation}

\medskip\noindent\emph{Conclusion.} By~\eqref{eq:UG},
\[
2kG-U=2k\,a_0-(2k+1)a_1-a_3+4k\,b_4-2b_5-2b_6-(4k+2)b_7-2b_8,
\]
and by~\eqref{eq:D} and~\eqref{eq:E},
\[
kD+k\Phi=(3k-1)a_0-(2k+1)a_1-a_3+4k\,b_4-2b_5-2b_6-(2k+2)b_7-2b_8 .
\]
The difference is $(kD+k\Phi)-(2kG-U)=(k-1)\,a_0+2k\,b_7\ge0$. Therefore $2kG-U\le kD+k\Phi\le 0$, which contradicts $G>U/(2k)$. For $k=2$ the classes that need three or four different colours are empty and the argument is unchanged.
\end{proof}

A maximum cut exists in every game, hence $\eps^*(k)\le 1/(2k)$. This is smaller than $1/(k-1)$ for every $k\ge3$. For $k=2$ it is known that every maximum cut is even a strong equilibrium~[2].

\section{\texorpdfstring{The constant is attained by a maximum cut at $k=3$}{The constant is attained by a maximum cut at k=3}}\label{sec:sharp}

\begin{proposition}\label{prop:sharp}
There is a $3$-colour game on $9$ vertices with a maximum cut that is not an $\eps$-approximate strong equilibrium for any $\eps<1/6$.
\end{proposition}

\begin{proof}
Label the vertices by the pairs $ij\in\{0,1,2\}^2$ in lexicographic order. The weights are given by the following symmetric matrix, with rows and columns in that order.

\begin{center}
{\small
\begin{tabular}{rrrrrrrrr}
0 & 0 & 0 & 1 & 1 & 2 & 1 & 2 & 1 \\
0 & 0 & 2 & 1 & 1 & 1 & 1 & 0 & 2 \\
0 & 2 & 0 & 1 & 2 & 0 & 1 & 1 & 1 \\
1 & 1 & 1 & 0 & 0 & 2 & 0 & 1 & 2 \\
1 & 1 & 2 & 0 & 0 & 0 & 2 & 1 & 1 \\
2 & 1 & 0 & 2 & 0 & 0 & 1 & 1 & 1 \\
1 & 1 & 1 & 0 & 2 & 1 & 0 & 2 & 0 \\
2 & 0 & 1 & 1 & 1 & 1 & 2 & 0 & 0 \\
1 & 2 & 1 & 2 & 1 & 1 & 0 & 0 & 0 \\
\end{tabular}}
\end{center}

Enumeration of all $3^9=19683$ colourings shows that the maximum cut weight is $30$. The colouring $s(ij)=i$ has cut weight $30$, and its payoffs are $8,6,6,6,8,6,6,6,8$. Let $s'(ij)=j$. It agrees with $s$ on the three vertices $ii$, and its payoffs are $6,7,7,7,6,7,7,7,6$. So the six vertices with $i\ne j$ are the movers, each goes from payoff $6$ to payoff $7$, and every mover gains the factor $7/6$, so $s$ is not an $\eps$-approximate strong equilibrium for any $\eps<1/6$.
\end{proof}

By Theorem~\ref{thm:main} every maximum cut of this instance is a $1/6$-approximate strong equilibrium, so the bound is attained. Other colourings of the same instance may well be $\eps$-approximate strong equilibria for smaller $\eps$, so the proposition says nothing about $\eps^*(3)$ itself.

\section{\texorpdfstring{A lower bound on $\eps^*(3)$}{A lower bound on eps*(3)}}\label{sec:lower}

For a $3$-colour instance and a colouring $s$ let $g(s)$ be the maximum, over colourings $s'\ne s$, of the minimum over the movers $v$ of the ratio $u_v(s')/u_v(s)$, where the ratio is $\infty$ if $u_v(s)=0<u_v(s')$ and $0$ if $u_v(s')=0$. Let $g=\min_s g(s)$. If $g>1$, then for every $\eps<g-1$ every colouring has a deviation in which every mover receives strictly more than $1+\eps$ times its old payoff, so the instance has no $\eps$-approximate strong equilibrium and $\eps^*(3)\ge g-1$.

\begin{proposition}\label{prop:lower}
The $3$-colour game on the $8$ vertices $0,\dots,7$ with the weight matrix below has $g-1=31943/428795\approx0.0744948$. Hence it has no $\eps$-approximate strong equilibrium for $\eps<31943/428795$, and $\eps^*(3)\ge 31943/428795>0.07449$.

\begin{center}
{\scriptsize\setlength{\tabcolsep}{3pt}
\begin{tabular}{rrrrrrrr}
0 & 646002 & 1000000 & 110406 & 514760 & 7422 & 91402 & 672939 \\
646002 & 0 & 781118 & 0 & 414635 & 46103 & 260866 & 446129 \\
1000000 & 781118 & 0 & 154989 & 514760 & 53525 & 460738 & 672939 \\
110406 & 0 & 154989 & 0 & 0 & 0 & 44584 & 133498 \\
514760 & 414635 & 514760 & 0 & 0 & 0 & 414635 & 0 \\
7422 & 46103 & 53525 & 0 & 0 & 0 & 46103 & 0 \\
91402 & 260866 & 460738 & 44584 & 414635 & 46103 & 0 & 0 \\
672939 & 446129 & 672939 & 133498 & 0 & 0 & 0 & 0 \\
\end{tabular}}
\end{center}
\end{proposition}

The value is obtained by exhaustive enumeration with exact integer arithmetic: for each of the $1094$ colourings up to renaming of the colours and each of the $3^8$ colourings $s'$, the minimum over movers of $u_v(s')/u_v(s)$ is compared as a fraction of integers. The minimum of $g(s)$ is attained at the colouring $s=(0,0,1,0,2,2,1,2)$, whose best deviation is $s'=(0,0,1,0,2,2,0,2)$: only vertex $6$ moves, and its payoff goes from $428795$ to $460738=428795+31943$. Hence $g=460738/428795=1+31943/428795$.

The $7$-vertex game with the following weight matrix has $g-1=10676343/143770468\approx0.0742596$, computed in the same way over $365$ colourings up to renaming and all $3^7$ deviations.

\begin{center}
{\scriptsize\setlength{\tabcolsep}{3pt}
\begin{tabular}{rrrrrrr}
0 & 644590126 & 1000000000 & 110155796 & 567073047 & 672796963 & 90420057 \\
644590126 & 0 & 778816567 & 0 & 457077574 & 446686851 & 259174300 \\
1000000000 & 778816567 & 0 & 154446811 & 567073047 & 672796963 & 457077574 \\
110155796 & 0 & 154446811 & 0 & 0 & 133094125 & 44291015 \\
567073047 & 457077574 & 567073047 & 0 & 0 & 0 & 457077574 \\
672796963 & 446686851 & 672796963 & 133094125 & 0 & 0 & 0 \\
90420057 & 259174300 & 457077574 & 44291015 & 457077574 & 0 & 0 \\
\end{tabular}}
\end{center}

\noindent The scripts that enumerate and evaluate the instances are at \url{https://github.com/ssenge/LAIF/tree/main/laif/max-k-cut-approximate-strong-equilibria}.

\section{Scope and open questions}

Theorem~\ref{thm:main} is a statement about maximum cuts. It does not say that every $\eps$-approximate strong equilibrium for small $\eps$ is a maximum cut, and by Proposition~\ref{prop:sharp} no better constant is possible for arbitrary maximum cuts at $k=3$. A better bound on $\eps^*(3)$ would need colourings that are not maximum cuts, or maximum cuts chosen among the many that a game may have. The lower bounds of Section~\ref{sec:lower} come from instances with at most $8$ vertices and are computed, not proved by hand. The exact value of $\eps^*(3)$, and the order of $\eps^*(k)$ for large $k$ between the bound $1/(2k)$ and the best lower bounds, are not determined here.

\section*{Use of AI}

The author chose the problems and is responsible for the content.

\end{document}